\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Catalan Numbers, Andr\'e's Reflection Principle, Bertrand's Ballot Theorem, and the Dyck--Parentheses--Tree Triad in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{CatalanBallot.lean}, namespace \texttt{CatalanBallot}) establishing the core enumerative theory of lattice paths, Andr\'e's reflection principle, Bertrand's ballot theorem, Catalan numbers, Dyck paths, balanced parentheses, and full (ordered) binary trees. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) binomial coefficient identities (symmetry, adjacent ratio, absorption, ballot subtraction, and central binomial recurrence) together with duplicate-free list cardinality and bijection utilities; (ii) an unconditional involutive formulation of Andr\'e's reflection map, exact reflection counts for paths hitting level $-k$ (and starting from any level $a > 0$), the weak ballot theorem $(u+1)\,W(u,d) = (u+1-d)\binom{u+d}{u}$, and Bertrand's strict ballot theorem $(a+b)\,S(a,b) = (a-b)\binom{a+b}{a}$ for $b < a$; (iii) the first-return decomposition of nonempty Dyck paths, the Segner convolution recurrence defining the Catalan numbers $C_n$, the division-free closed form $(n+1)C_n = \binom{2n}{n}$, the binomial difference formula $C_n = \binom{2n}{n} - \binom{2n}{n+1}$, the linear recurrence $(n+2)C_{n+1} = 2(2n+1)C_n$, positivity, and initial values $C_0,\dots,C_5$; (iv) the exact equivalence between the prefix-balance predicate and the context-free grammar $S \to \varepsilon \mid (S)S$ for balanced parentheses; (v) full binary trees, the leaf-count identity $L(t) = I(t)+1$, and the Segner enumeration of trees with $n$ internal nodes; and (vi) constructive type-level bijections (\texttt{Equiv}) linking Dyck paths of length $2n$, balanced parentheses strings of length $2n$, and full binary trees with $n$ internal nodes, culminating in the unified Catalan triad theorem. All 32 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{reflectFrom\_invol} depending solely on \texttt{propext}).
\end{abstract}



\section{Introduction}
The Catalan numbers $C_0 = 1, C_1 = 1, C_2 = 2, C_3 = 5, C_4 = 14, C_5 = 42, \dots$ and Bertrand's ballot theorem form one of the foundational pillars of enumerative combinatorics \cite{stanley2015,feller1968,graham1994}. Their classical proof connects three distinct ideas: (1) reflecting lattice paths after the first crossing of a forbidden level (Andr\'e's reflection principle, 1887); (2) decomposing nonempty Dyck paths at their first return to height~$0$ (yielding Segner's quadratic recurrence, 1758); and (3) exhibiting explicit, invertible bijections between Dyck paths, balanced parentheses strings, and full binary trees.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{CatalanBallot.lean}, namespace \texttt{CatalanBallot}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of all 32 key declarations are archived verbatim in \texttt{anc/verification.log}.

\section{Binomial Coefficients and List Cardinality}

Binomial coefficients $\binom{n}{k}$ (\texttt{choose}) are defined recursively by Pascal's identity: $\binom{n}{0} = 1$, $\binom{0}{k+1} = 0$, and $\binom{n+1}{k+1} = \binom{n}{k} + \binom{n}{k+1}$. We establish symmetry $\binom{n}{k} = \binom{n}{n-k}$ for $k \le n$ (\texttt{choose\_symm}), the vanishing lemma $\binom{n}{k} = 0$ for $n < k$ (\texttt{choose\_eq\_zero\_of\_lt}), and three multiplicative identities proved over $\mathbb{N}$ without division:
\begin{align*}
(k+1)\binom{n}{k+1} &= (n-k)\binom{n}{k} && (\texttt{choose\_succ\_mul}), \\
(k+1)\binom{n+1}{k+1} &= (n+1)\binom{n}{k} && (\texttt{mul\_choose\_succ}), \\
(u+1)\!\left(\binom{u+d}{u} - \binom{u+d}{u+1}\right) &= (u+1-d)\binom{u+d}{u} && (\texttt{mul\_choose\_sub\_eq}), \\
(n+1)\binom{2n+2}{n+1} &= 2(2n+1)\binom{2n}{n} && (\texttt{choose\_two\_mul\_succ}).
\end{align*}
Notice that \texttt{mul\_choose\_succ} follows directly from \texttt{choose\_succ\_mul} via Pascal's recurrence, and \texttt{choose\_two\_mul\_succ} follows immediately from \texttt{mul\_choose\_succ} and symmetry $\binom{2n+1}{n} = \binom{2n+1}{n+1}$.

To handle finite sums and enumerations cleanly with structural recursion, the formalization provides proof-carrying combinators \texttt{sumLt} and \texttt{flatMapLt} over $\{k \in \mathbb{N} \mid k < m\}$, linked to \texttt{sumRange}. Cardinality transfer is anchored by the list bijection principle \texttt{length\_eq\_of\_bij}: if two duplicate-free lists support mutually inverse maps, they have equal length. We also define a constructive type-level equivalence structure \texttt{Equiv} ($\alpha \simeq \beta$) with \texttt{symm} and \texttt{trans}.

\section{Andr\'e's Reflection Principle and Bertrand's Ballot Theorem}

A lattice path (\texttt{Path := List Step}) consists of steps \texttt{Step.up} ($\Delta = +1$) and \texttt{Step.down} ($\Delta = -1$). Writing $u(p) = \texttt{upCount p}$ and $d(p) = \texttt{downCount p}$, we have $u(p) + d(p) = |p|$ and net height $h(p) = u(p) - d(p) \in \mathbb{Z}$. The recursive list \texttt{pathsWithCounts u d} enumerates all paths with exactly $u$ up steps and $d$ down steps, with duplicate-freeness (\texttt{nodup\_pathsWithCounts}), completeness (\texttt{mem\_pathsWithCounts\_iff}), and cardinality
\[
|\texttt{pathsWithCounts u d}| = \binom{u+d}{u} \qquad (\texttt{pathsWithCounts\_card}),
\]
proved directly by induction matching Pascal's recurrence.

\begin{definition}[Reflection Map]
Write \texttt{reflectSteps} for the map swapping \texttt{up} and \texttt{down} everywhere. Given starting height $c \in \mathbb{Z}$ and target height $t \in \mathbb{Z}$, define \texttt{reflectFrom c t p} recursively by:
\begin{align*}
\texttt{reflectFrom } c\; t\; [] &= [], \\
\texttt{reflectFrom } c\; t\; (s :: r) &=
\begin{cases}
\texttt{reflectSteps }(s :: r) & \text{if } c = t, \\
s :: \texttt{reflectFrom } (c + \Delta(s))\; t\; r & \text{if } c \neq t.
\end{cases}
\end{align*}
Let \texttt{hitsFrom c t p} denote the boolean predicate checking whether some prefix of $p$ starting from height $c$ reaches height $t$.
\end{definition}

Because the condition $c = t$ is tested strictly before stepping into the suffix, reflecting the tail preserves the first-hit position verbatim. Consequently:
\begin{enumerate}
\item \texttt{reflectFrom c t} is unconditionally an involution (\texttt{reflectFrom\_invol}, depending solely on \texttt{propext}).
\item \texttt{hitsFrom c t (reflectFrom c t p) = hitsFrom c t p} (\texttt{hitsFrom\_reflectFrom}).
\item If \texttt{hitsFrom c t p = true}, then the reflected up-count satisfies the exact integer invariant
\[
u(\texttt{reflectFrom } c\; t\; p) = (t - c) + d(p) \qquad (\texttt{upCount\_reflectFrom\_of\_hits}).
\]
\item By the discrete intermediate value theorem (\texttt{hitsFrom\_of\_between}), if $t \le c$ and $c + h(p) \le t$, then \texttt{hitsFrom c t p = true}.
\end{enumerate}

\begin{theorem}[Andr\'e's Reflection Principle]
For all $u, d, k \in \mathbb{N}$ with $k \le d \le u + k$, the number of paths with $u$ up steps and $d$ down steps that hit height $-k$ equals $\binom{u+d}{u+k}$ (\texttt{andre\_reflection\_card}). More generally, for any starting height $a \in \mathbb{N}$ with $d \le u + a$, the number of paths with $u$ up steps and $d$ down steps starting at height $a$ that hit height $0$ equals $\binom{u+d}{u+a}$ (\texttt{andre\_reflection\_from\_level}), where the binomial coefficient vanishes for $d < a$.
\end{theorem}
\begin{proof}
Setting $c = 0$ and $t = -k$, the invariants above show that \texttt{reflectFrom 0 (-k)} restricts to an involutive bijection between paths in \texttt{pathsWithCounts u d} hitting $-k$ and all paths in \texttt{pathsWithCounts (d - k) (u + k)}, because every path in the latter has final height $(d-k)-(u+k) = d - u - 2k \le -k$ and hence hits $-k$ by \texttt{hitsFrom\_of\_between}. By \texttt{length\_eq\_of\_bij}, \texttt{pathsWithCounts\_card}, and \texttt{choose\_symm}, the count is $\binom{u+d}{d-k} = \binom{u+d}{u+k}$. Shifting heights yields \texttt{andre\_reflection\_from\_level}.
\end{proof}

Let \texttt{staysNonneg} test that every prefix stays at height $\ge 0$, and let \texttt{staysPos} test that every nonempty prefix stays at height $\ge 1$. Write $W(u,d) := \texttt{weakBallotCount u d}$ and $S(a,b) := \texttt{strictBallotCount a b}$ for the respective counts in \texttt{pathsWithCounts}.

\begin{theorem}[Weak and Strict Ballot Theorems]
\begin{enumerate}
\item \textbf{Weak Ballot Theorem:} For all $u, d \in \mathbb{N}$ with $d \le u + 1$,
\[
W(u, d) = \binom{u+d}{u} - \binom{u+d}{u+1} \quad (\texttt{weakBallotCount\_eq\_sub})
\]
and
\[
(u + 1)\, W(u, d) = (u + 1 - d)\binom{u+d}{u} \quad (\texttt{weak\_ballot\_theorem}).
\]
\item \textbf{Bertrand's Ballot Theorem:} For all $a, b \in \mathbb{N}$ with $b < a$,
\[
(a + b)\, S(a, b) = (a - b)\binom{a+b}{a} \quad (\texttt{bertrand\_ballot\_theorem}).
\]
\item \textbf{Shifted Strict Positivity:} For $a \ge 1$ and $d \le u + a$, the number of paths starting at height $a$ with $u$ up steps and $d$ down steps that stay $\ge 1$ at every prefix equals $\binom{u+d}{u} - \binom{u+d}{u+a}$ (\texttt{strictPosFrom\_card}).
\end{enumerate}
\end{theorem}
\begin{proof}
A path fails \texttt{staysNonneg} iff it hits $-1$ (\texttt{not\_staysNonneg\_iff\_hits\_neg\_one}). Subtracting the count from \texttt{andre\_reflection\_card} with $k = 1$ (and observing the empty set when $d = 0$) gives \texttt{weakBallotCount\_eq\_sub}, and multiplying by $u+1$ via \texttt{mul\_choose\_sub\_eq} yields \texttt{weak\_ballot\_theorem}. For Bertrand's theorem, write $a = u + 1$ with $b \le u$. Removing the mandatory initial \texttt{up} step gives a bijection $S(u+1, b) = W(u, b)$ (\texttt{strictBallotCount\_succ\_eq\_weak}). Applying \texttt{weak\_ballot\_theorem} and \texttt{mul\_choose\_succ} and cancelling $u + 1 > 0$ completes the proof. Part~(3) is complementary to \texttt{andre\_reflection\_from\_level}.
\end{proof}

\section{Dyck Paths, Segner Recurrence, and Closed Form}

A \emph{Dyck path} of semilength $n$ (length $2n$) is a path in \texttt{dyckPaths n} having $n$ up steps, $n$ down steps, and satisfying \texttt{staysNonneg} (equivalently \texttt{nonnegFrom 0}). Setting $u = d = n$ in \texttt{weak\_ballot\_theorem} immediately yields:
\[
(n + 1)\,|\texttt{dyckPaths n}| = \binom{2n}{n} \qquad (\texttt{dyckPaths\_card\_closed}).
\]

To connect Dyck paths with the Segner recurrence, we implement a linear-time first-return splitter \texttt{splitFirstReturn} backed by \texttt{splitReturnAux}, which locates the first \texttt{down} step encountered at depth~$0$. We prove both exact round-tripping (\texttt{splitFirstReturn\_wrap}) and soundness (\texttt{splitReturnAux\_sound}), yielding the unique first-return decomposition (\texttt{dyck\_first\_return\_decompose}): every nonempty Dyck path $p$ decomposes uniquely as
\[
p = \mathrm{up} :: (a \mathbin{+\!+} \mathrm{down} :: b),
\]
where $a$ and $b$ are smaller Dyck paths.

Define \texttt{dyckRec n} by Segner recursion over $k \in \{0, \dots, n\}$ using \texttt{flatMapLt}. Uniqueness of the first-return split implies \texttt{nodup\_dyckRec}, and membership equivalence with \texttt{dyckPaths n} implies $|\texttt{dyckPaths n}| = |\texttt{dyckRec n}|$ (\texttt{dyckPaths\_card\_eq\_dyckRec\_card}).

\begin{definition}[Catalan Numbers]
Define \texttt{catalan : Nat -> Nat} directly by the Segner convolution recurrence:
\[
C_0 = 1, \qquad C_{n+1} = \sum_{k=0}^{n} C_k\, C_{n-k} \qquad (\texttt{catalan\_zero},\; \texttt{catalan\_succ}).
\]
\end{definition}

\begin{theorem}[Main Catalan Theorems]
For every $n \in \mathbb{N}$:
\begin{enumerate}
\item $|\texttt{dyckPaths n}| = C_n$ (\texttt{dyckPaths\_card\_eq\_catalan}).
\item $|\texttt{dyckPaths (n+1)}| = \sum_{k=0}^{n} |\texttt{dyckPaths k}|\,|\texttt{dyckPaths (n-k)}|$ (\texttt{dyckPaths\_segner}).
\item $(n + 1)\,C_n = \binom{2n}{n}$ (\texttt{catalan\_closed\_form}).
\item $C_n = \binom{2n}{n} - \binom{2n}{n+1}$ (\texttt{catalan\_eq\_choose\_sub}).
\item $(n + 2)\,C_{n+1} = 2(2n + 1)\,C_n$ (\texttt{catalan\_succ\_mul}).
\item $C_n > 0$ (\texttt{catalan\_pos}), and $C_0 = 1, C_1 = 1, C_2 = 2, C_3 = 5, C_4 = 14, C_5 = 42$ (\texttt{catalan\_values}).
\end{enumerate}
\end{theorem}
\begin{proof}
Structural induction gives $|\texttt{dyckRec n}| = C_n$ (\texttt{dyckRec\_card\_eq\_catalan}), hence~(1) and~(2). Combining~(1) with \texttt{dyckPaths\_card\_closed} and \texttt{weakBallotCount\_eq\_sub} yields~(3) and~(4). For~(5), apply \texttt{catalan\_closed\_form} to \texttt{choose\_two\_mul\_succ} and cancel $n + 1 > 0$. Positivity~(6) follows from the explicit witness $\mathrm{up}^n \mathbin{+\!+} \mathrm{down}^n \in \texttt{pathsWithCounts n n}$, and the initial values follow by unwinding the Segner recurrence.
\end{proof}

\section{Balanced Parentheses, Full Binary Trees, and Explicit Bijections}

Let \texttt{Paren} be the two-symbol alphabet $\{\texttt{open}, \texttt{close}\}$ and \texttt{Parens := List Paren}. The step-renaming maps \texttt{dyckToParens} and \texttt{parensToDyck} are exact inverses. Define two characterizations of balanced parentheses:
\begin{itemize}
\item The boolean prefix-balance check \texttt{isBalancedBool s := isDyckBool (parensToDyck s)}.
\item The inductive context-free grammar \texttt{Balanced : Parens -> Prop} generated by \texttt{empty : Balanced []} and
\[
\texttt{wrap\_seq} : \texttt{Balanced a} \to \texttt{Balanced b} \to \texttt{Balanced (open :: (a ++ close :: b))}.
\]
\end{itemize}
By induction on the grammar and strong induction on length using \texttt{dyck\_first\_return\_decompose}, we prove \texttt{balanced\_iff\_isBalancedBool}:
\[
\texttt{Balanced s} \iff \texttt{isBalancedBool s = true}.
\]
Setting \texttt{allBalancedParens n := (dyckPaths n).map dyckToParens}, we establish duplicate-freeness, exact characterization ($s \in \texttt{allBalancedParens n} \iff |s| = 2n \land \texttt{Balanced s}$), and $|\texttt{allBalancedParens n}| = C_n$ (\texttt{allBalancedParens\_card\_eq\_catalan}).

Full (ordered) binary trees are defined by the inductive type \texttt{BinTree} with constructors \texttt{leaf} and \texttt{node l r}. Writing $I(t) := \texttt{internalNodes t}$ and $L(t) := \texttt{leaves t}$, structural induction yields the classic identity $L(t) = I(t) + 1$ (\texttt{leaves\_eq\_internalNodes\_succ}). The Segner enumeration \texttt{allBinTrees n} collects all full binary trees with $n$ internal nodes ($n+1$ leaves), proved duplicate-free (\texttt{nodup\_allBinTrees}), complete (\texttt{mem\_allBinTrees\_iff}), and of cardinality $C_n$ (\texttt{allBinTrees\_card\_eq\_catalan}).

Define the canonical encoding \texttt{treeToParens : BinTree -> Parens} by
\begin{align*}
\texttt{treeToParens leaf} &= [], \\
\texttt{treeToParens (node l r)} &= \texttt{open} :: (\texttt{treeToParens l} \mathbin{+\!+} \texttt{close} :: \texttt{treeToParens r}),
\end{align*}
and its fuel-bounded inverse \texttt{parensToTree : Parens -> BinTree} which parses via \texttt{splitFirstReturn}. Both exact round-trip laws are verified:
\begin{align*}
\texttt{parensToTree (treeToParens t)} &= t && (\texttt{parensToTree\_treeToParens}), \\
\texttt{Balanced s} \implies \texttt{treeToParens (parensToTree s)} &= s && (\texttt{treeToParens\_parensToTree}).
\end{align*}

\begin{theorem}[Explicit Bijections and Unified Catalan Triad]
For every $n \in \mathbb{N}$, define the subtypes \texttt{DyckPath n}, \texttt{BalancedParens n}, and \texttt{FullBinTree n}. Then:
\begin{enumerate}
\item There are constructive type-level bijections
\begin{align*}
\texttt{dyckParensEquiv n} &: \texttt{DyckPath n} \simeq \texttt{BalancedParens n}, \\
\texttt{treeParensEquiv n} &: \texttt{FullBinTree n} \simeq \texttt{BalancedParens n},
\end{align*}
and their composition $\texttt{treeDyckEquiv n} : \texttt{FullBinTree n} \simeq \texttt{DyckPath n}$.
\item All three finite enumerations have cardinality $C_n$ (\texttt{catalan\_triad\_eq}):
\[
|\texttt{dyckPaths n}| = C_n \;\land\;
|\texttt{allBalancedParens n}| = C_n \;\land\;
|\texttt{allBinTrees n}| = C_n.
\]
\end{enumerate}
\end{theorem}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CatalanBallot.lean} (1{,}895 lines, 78{,}601 bytes, zero imports) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 32 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 31 depend on the standard triple \texttt{[propext, Classical.choice, Quot.sound]} and 1 (\texttt{reflectFrom\_invol}) depends solely on \texttt{[propext]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Binomial symmetry & \texttt{choose\_symm} & \texttt{propext, Classical.choice, Quot.sound} \\
Adjacent binomial ratio & \texttt{choose\_succ\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Absorption identity & \texttt{mul\_choose\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Ballot subtraction identity & \texttt{mul\_choose\_sub\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Central binomial recurrence & \texttt{choose\_two\_mul\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Path enumeration cardinality & \texttt{pathsWithCounts\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Reflection involution & \texttt{reflectFrom\_invol} & \texttt{propext} \\
Reflected up-count invariant & \texttt{upCount\_reflectFrom\_of\_hits} & \texttt{propext, Classical.choice, Quot.sound} \\
Discrete intermediate value & \texttt{hitsFrom\_of\_between} & \texttt{propext, Classical.choice, Quot.sound} \\
Andr\'e reflection ($-k$) & \texttt{andre\_reflection\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Andr\'e reflection (level $a$) & \texttt{andre\_reflection\_from\_level} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak ballot subtraction & \texttt{weakBallotCount\_eq\_sub} & \texttt{propext, Classical.choice, Quot.sound} \\
Weak ballot theorem & \texttt{weak\_ballot\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Strict/weak ballot shift & \texttt{strictBallotCount\_succ\_eq\_weak} & \texttt{propext, Classical.choice, Quot.sound} \\
Bertrand's ballot theorem & \texttt{bertrand\_ballot\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Shifted strict positivity & \texttt{strictPosFrom\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Dyck first-return decomposition & \texttt{dyck\_first\_return\_decompose} & \texttt{propext, Classical.choice, Quot.sound} \\
Dyck closed-form count & \texttt{dyckPaths\_card\_closed} & \texttt{propext, Classical.choice, Quot.sound} \\
Dyck count equals $C_n$ & \texttt{dyckPaths\_card\_eq\_catalan} & \texttt{propext, Classical.choice, Quot.sound} \\
Dyck Segner recurrence & \texttt{dyckPaths\_segner} & \texttt{propext, Classical.choice, Quot.sound} \\
Catalan closed form & \texttt{catalan\_closed\_form} & \texttt{propext, Classical.choice, Quot.sound} \\
Catalan binomial difference & \texttt{catalan\_eq\_choose\_sub} & \texttt{propext, Classical.choice, Quot.sound} \\
Catalan linear recurrence & \texttt{catalan\_succ\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Catalan positivity & \texttt{catalan\_pos} & \texttt{propext, Classical.choice, Quot.sound} \\
Catalan initial values $C_0$--$C_5$ & \texttt{catalan\_values} & \texttt{propext, Classical.choice, Quot.sound} \\
Balanced grammar iff prefix & \texttt{balanced\_iff\_isBalancedBool} & \texttt{propext, Classical.choice, Quot.sound} \\
Balanced parentheses count & \texttt{allBalancedParens\_card\_eq\_catalan} & \texttt{propext, Classical.choice, Quot.sound} \\
Leaf count $L(t) = I(t)+1$ & \texttt{leaves\_eq\_internalNodes\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Full binary tree count & \texttt{allBinTrees\_card\_eq\_catalan} & \texttt{propext, Classical.choice, Quot.sound} \\
Round-trip tree--parens--tree & \texttt{parensToTree\_treeToParens} & \texttt{propext, Classical.choice, Quot.sound} \\
Round-trip parens--tree--parens & \texttt{treeToParens\_parensToTree} & \texttt{propext, Classical.choice, Quot.sound} \\
Unified Catalan triad theorem & \texttt{catalan\_triad\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 32-declaration Lean~4.37.1 kernel axiom audit of \texttt{CatalanBallot.lean} (namespace \texttt{CatalanBallot}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{stanley2015}
R.~P. Stanley, \emph{Catalan Numbers}, Cambridge University Press, 2015.
\bibitem{feller1968}
W.~Feller, \emph{An Introduction to Probability Theory and Its Applications}, Vol.~1, 3rd ed., Wiley, 1968.
\bibitem{graham1994}
R.~L. Graham, D.~E. Knuth, and O.~Patashnik, \emph{Concrete Mathematics}, 2nd ed., Addison-Wesley, 1994.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}